\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Nonreal roots of local h-polynomials of barycentric subdivisions},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\sd}{sd}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\conv}{conv}

\title{Nonreal roots of local \texorpdfstring{$h$}{h}-polynomials of barycentric subdivisions}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
In 2025, Athanasiadis asked whether the local $h$-polynomial of the barycentric
subdivision of every CW-regular subdivision of a simplex is real-rooted.
We give a negative answer in the least possible dimension, five, using a
subdivision with $97$ cells whose restriction to each proper face is
unsubdivided. More generally, for each integer $m\ge 0$ we construct a
subdivision with the same proper face restrictions and local
$h$-polynomial $(21+2m)x(1+x)^4+111x^2(1+x)^2+93x^3$ after barycentric
subdivision. All five roots are real for $m\le 6$, and zero is the
unique real root for $m\ge 7$. The construction inserts disks with a
common boundary inside a simplex. Counting chains in the resulting
face poset gives the polynomial, and the substitution $x/(1+x)^2$
reduces the root count to a quadratic. In dimensions at most four,
real-rootedness follows by factoring the local polynomial using its
nonnegative $\gamma$-coefficients.
\end{abstract}

\vspace{4pt}
{\small
\noindent\textbf{Keywords:} Local \textit{h}-polynomial, Barycentric subdivision, Regular CW complex, Real-rootedness\\[2pt]
}

\section{Introduction}

In Question~1.5 of \cite{Athanasiadis2025}, Athanasiadis asks whether
barycentric subdivision yields a real-rooted local $h$-polynomial for
every CW-regular subdivision of a simplex. We answer the question in the
negative in the least possible dimension, five, with a subdivision
that leaves every proper simplex face unsubdivided.

Stanley introduced the local $h$-polynomial to record the contribution
of a subdivision to the $h$-polynomial of a simplicial complex
\cite{Stanley1992}; see \cite{Chan1994,Athanasiadis2016,KatzStapledon2016}
for foundational properties, characterizations, and broader algebraic
settings. It is an alternating sum of the $h$-polynomials of
the face restrictions. For global $h$-polynomials of barycentric
subdivisions, real-rootedness was established by Brenti and Welker
\cite{BrentiWelker2008} (see \cite{Branden2015} for background on
real-rootedness in combinatorics). Athanasiadis proved real-rootedness after
barycentric subdivision for geometric triangulations
\cite[Theorem~1.2]{Athanasiadis2025} and explained that the proof also
applies to quasi-geometric simplicial subdivisions. In our family,
all proper restrictions, and hence all their contributions to the
alternating sum, are independent of the parameter. Thus the loss of
real-rootedness in passing to regular CW inputs can result entirely
from changes in the interior.

\begin{theorem}\label{thm:family}
Let $V$ be a set of six vertices. For each integer $m\ge 0$ there is a
CW-regular subdivision $\Gamma_m$ of $2^V$ with $83+2m$ nonempty cells
and with the ordinary simplex cell structure on each proper face, such that
\begin{equation}\label{eq:main}
\ell_V(\sd\Gamma_m,x)
 = (21+2m)x(1+x)^4+111x^2(1+x)^2+93x^3.
\end{equation}
For $0\le m\le 6$ this polynomial has five distinct real roots. For
$m\ge 7$ its only real root is a simple root at zero.
\end{theorem}

\begin{corollary}\label{cor:dimension}
For every CW-regular subdivision of a simplex of dimension at most
four, the local $h$-polynomial of its barycentric subdivision is
real-rooted. The subdivision $\Gamma_7$ gives a $97$-cell counterexample
in dimension five.
\end{corollary}

The construction starts with a regular CW structure on an inner simplex
and joins its boundary to the prescribed outer boundary by a shell.
Inserting a disk in the inner top cell realizes an unzipping of the
face poset. Reading's unzipping formula for the $\mathbf{cd}$-index \cite{Stanley1994,Reading2004},
as presented by Murai and Nevo
\cite[Lemma~2.7]{MuraiNevo2014}, explains the uniform increment of the
local polynomial. We count chains directly to obtain the full
polynomial, including the base coefficients that determine the exact
transition at $m=7$. Corollary~\ref{cor:dimension} follows from the
local $\gamma$-nonnegativity theorem of Juhnke-Kubitzke, Murai and Sieg
\cite[Theorem~1.3]{JMS2019}.

\section{CW subdivisions and chain enumerators}\label{sec:prelim}

Let $V$ be a nonempty finite set and let $n=|V|$. A CW-regular
subdivision of $2^V$ is a finite regular CW complex $\Gamma$ with a
order-preserving carrier map $\sigma$ from its face poset onto $2^V$
\cite[Section~2.3]{JMS2019}. For each nonempty $F\subseteq V$, the
cells with carrier contained in $F$ form a subcomplex $\Gamma_F$
homeomorphic to a $(|F|-1)$-ball, and the open cells with carrier $F$
are its interior cells. We include a formal empty face with empty
carrier. In particular, $\Gamma_\varnothing$ has no nonempty cells.

The barycentric subdivision $\sd\Gamma$ is the simplicial complex of
chains of nonempty cells ordered by closure containment. A nonempty
chain has the carrier of its largest cell, so its restrictions are
$\sd\Gamma_F$. For a cell complex $K$ let $C_K(z)$ count its chains of
nonempty cells by length, with the empty chain counted once. The
face-number definition of the $h$-polynomial and Stanley's local
$h$-polynomial give
\begin{align}
h(\sd\Gamma_F,x)
 &= (1-x)^{|F|}C_{\Gamma_F}\!\left(\frac{x}{1-x}\right),
 \label{eq:h}\\
\ell_V(\sd\Gamma,x)
 &= \sum_{F\subseteq V}(-1)^{n-|F|}h(\sd\Gamma_F,x).
 \label{eq:local}
\end{align}
Here $h(\sd\Gamma_\varnothing,x)=1$. We include the zero polynomial
in our real-rooted convention.

\section{The subdivision with fixed proper faces}\label{sec:construction}

\subsection{The inner boundary and the shell}\label{sec:shell}

Take a geometric $5$-simplex $P$ with vertex set labelled by $V$, and
let $T$ be its half-scale homothetic copy about the barycenter. Write
$v_0,\ldots,v_5$ for the vertices of $T$ and
$F_i=\conv(v_0,\ldots,v_i)$. On $\partial T$, take two open cells
$e_i^+,e_i^-$ of each dimension $0\le i\le 4$, with respective closures
\begin{equation}\label{eq:inner}
E_i^+=F_i,\qquad
E_i^-=\partial F_{i+1}\setminus\relint(F_i).
\end{equation}
For $i>0$, the minus closure is the cone from $v_{i+1}$ over
$\partial F_i$, so both closures are $i$-balls with boundary
$\partial F_i$. For $i=0$ they are the two distinct vertices $v_0,v_1$.
For each $i$, the decomposition
$\partial F_{i+1}=E_i^+\cup E_i^-$ has intersection $\partial F_i$.
Induction therefore shows that the boundary of either $i$-cell is
the union of all lower-dimensional cells of this structure. In
particular any inner cell of lower dimension lies below either inner
cell of higher dimension.

The radial map that takes the point $(y,s)$ of $\partial T\times[0,1]$
to the point at scale $1+s$ from the common barycenter through $y$
is a homeomorphism onto the closed shell. Keep the ordinary open
faces on $\partial P$ and take the open prisms $e_i^\pm\times(0,1)$
in the shell. A prism closure is a product of a closed ball with
$[0,1]$. Its boundary at the inner end is $E_i^\pm$, and its lateral
boundary is the union of closed prisms over the boundary cells of
$E_i^\pm$. At the outer end its boundary is a union of ordinary
simplex faces, since each set in \eqref{eq:inner} is a subcomplex of
the ordinary boundary of $T$. Together with $\operatorname{int}(T)$
these cells give the subdivision for $m=0$.

\subsection{Disks and intervening cells}\label{sec:disks}

Set $S=F_4$. Use coordinates $(y,t)$ on $T$ via
$(1-t)y+tv_5$, where $y\in S$ and $0\le t\le 1$, with all points
at $t=1$ identified. Let $f(y)$ be the minimum of the five
barycentric coordinates of $y$ in $S$. For $j=0,\ldots,m$, let
$D_j$ be the graph
\begin{equation}\label{eq:disks}
t=\frac{j}{m+1}f(y),\qquad y\in S.
\end{equation}
Thus $D_0=S$. The graphs are copies of $S$ and meet along their common
boundary $\partial S$, where $f=0$. Over $\relint(S)$ the heights
strictly increase with $j$, and every height is below $1$.

For $1\le j\le m$ the closed region between $D_{j-1}$ and $D_j$ is a
$5$-ball. Indeed, subtracting the lower height identifies it with the
full-dimensional convex polytope
\[
 \bigl\{(y,u):y\in S,\quad 0\le u\le f(y)/(m+1)\bigr\}.
\]
The upper bound is a family of five affine inequalities, one for
each barycentric coordinate. The fibers over $\partial S$ are
singletons, so the polytope boundary consists exactly of the upper
and lower graphs. Thus the attaching boundary of the region is
$D_{j-1}\cup D_j$.

The remaining closed region above $D_m$ is also a $5$-ball. Apply
the affine change of height
$t\mapsto h_m(y)+(1-h_m(y))t$, where $h_m(y)=mf(y)/(m+1)$.
This gives a continuous bijection from the compact simplex $T$
onto the region, with the same identification at $v_5$, and hence
a homeomorphism. It fixes all segments above $\partial S$, and
sends $S$ to $D_m$. The boundary of the region therefore has $D_m$
in place of $S$ and keeps the other boundary cells of $T$.

Replace the open top cell of $T$ by the interiors of these $m+1$
closed $5$-balls and the open disks $D_j\setminus\partial S$ for
$1\le j\le m$.
The open cells partition $P$, and the boundary of each closed cell
is a union of lower-dimensional cells. In increasing dimension,
the union of the closed cells is obtained by attaching closed
balls along their boundary homeomorphisms onto those subcomplexes.
At each step the attachment space maps continuously and bijectively
to a subspace of $P$, and compactness makes this map a homeomorphism.
This gives a regular CW structure, denoted by $\Gamma_m$.

Give each open cell in $\partial P$ its own simplex face as carrier,
and give every other cell full carrier $V$. For a proper face $F$
the restriction is the ordinary closed face of $P$. For $V$ the
restriction is all of $P$ and the cells of full carrier are exactly
the interior cells. This verifies the carrier conditions in
Section~\ref{sec:prelim}. There are $2^6-2=62$ outer cells, ten
inner boundary cells, ten open prisms, one upper open cell, and
$2m$ cells from the new disks and intervening regions.

\section{Enumeration and root counts}\label{sec:enumeration}

\subsection{The base subdivision}\label{sec:base}

Let $U_r=U_r(z)$ enumerate chains of nonempty proper subsets of an
$r$-element set, including the empty chain. Grouping nonempty chains
by their largest subset gives
\begin{equation}\label{eq:U}
U_0=1,\qquad U_r=1+\sum_{b=1}^{r-1}\binom rb zU_b
\quad(r\ge 1).
\end{equation}
Put $q=1+2z$. At the outer end of the prism over $E_i^+$, all the
nonempty faces on $i+1$ vertices occur. At the outer end of the
prism over $E_i^-$, the nonempty proper faces on $i+2$ vertices
occur with the single facet $F_i$ excluded. The corresponding
chain enumerators are
\begin{align}
J_i^+ &=(1+z)U_{i+1}, \label{eq:Jplus}\\
J_i^- &= 1+\sum_{b=1}^{i+1}
 \left(\binom{i+2}{b}-\mathbf 1_{\{b=i+1\}}\right)zU_b.
 \label{eq:Jminus}
\end{align}
These formulas again group chains by their largest face.

In $\Gamma_0$, chains using no prism are either entirely outer or
entirely in the inner complex, with the empty chain common to both.
Their enumerator is $U_6+(1+z)q^5-1$. For a chain using a prism,
fix its first prism, over an inner $i$-cell. Before this prism the
chain is entirely inner or entirely outer, since inner and outer
cells are incomparable. The corresponding enumerators of initial
chains are $(1+z)q^i$ and $J_i^\pm$, with the empty chain common
to both. After the first prism, each higher prism dimension allows
either of its two cells or neither. Thus
\begin{equation}\label{eq:base-chain}
\begin{split}
C_{\Gamma_0}(z)
  &= U_6+(1+z)q^5-1\\
  &\quad+\sum_{i=0}^{4}zq^{4-i}
       \bigl(2(1+z)q^i+J_i^++J_i^--2\bigr).
\end{split}
\end{equation}
Substituting \eqref{eq:U}--\eqref{eq:Jminus} into \eqref{eq:base-chain}
gives the coefficients, in increasing degree,
\[
(1,83,846,3156,5408,4344,1328).
\]

Each proper restriction of size $r\ge 1$ has chain enumerator
$(1+z)U_r$. Thus \eqref{eq:h} and \eqref{eq:local}, with
$z=x/(1-x)$, give
\begin{equation}\label{eq:base-local}
\begin{split}
\ell_V(\sd\Gamma_0,x)
 &= (1-x)^6 C_{\Gamma_0}(z)+1\\
 &\quad +\sum_{r=1}^5(-1)^{6-r}\binom 6r(1-x)^r(1+z)U_r(z)\\
 &=21x+195x^2+441x^3+195x^4+21x^5.
\end{split}
\end{equation}

\subsection{The increment from a disk}\label{sec:increment}

The chains ending at the upper $5$-cell have the same enumerator
as in $\Gamma_0$, because its boundary face poset only replaces
$D_0$ by $D_m$. Each new disk contributes $zq^4$ for chains
ending there, since the boundary of $S$ has two cells in each of
the four lower dimensions, with full comparability between
distinct dimensions. Each intervening $5$-cell contributes
$zq^5$, since the pair of disks in its boundary supplies one
additional dimension with two choices of cell. The other
chain-ending contributions are unchanged. It follows that
\begin{equation}\label{eq:delta}
C_{\Gamma_m}(z)-C_{\Gamma_0}(z)
   = mzq^4(1+q)=2mz(1+z)(1+2z)^4.
\end{equation}
All proper terms in \eqref{eq:local} are fixed, and applying
\eqref{eq:h} to \eqref{eq:delta} gives the local increment
$2mx(1+x)^4$. Combining it with \eqref{eq:base-local} yields
\eqref{eq:main}.

At the poset level the insertion between $D_{j-1}$ and the upper
$5$-cell unzips that cover. It adds $D_j$ and the intervening
$5$-cell, makes the upper cell cover $D_j$ in place of $D_{j-1}$,
and makes the intervening cell cover both disks. For comparison
with Reading's formula, attach one exterior $5$-cell along
$\partial P$ and adjoin a greatest element to the resulting
sphere face poset with its empty face. The lower interval of
the cover has two elements in each of four intermediate ranks
and hence $\mathbf{cd}$-index $\mathbf c^4$. Indeed each set of
ranks $A$ supports $2^{|A|}$ chains, giving flag $h$-entry $1$ by
inclusion--exclusion, as in $(\mathbf a+\mathbf b)^4$.
The upper interval has index $1$. Reading's formula
\cite[Lemma~2.7]{MuraiNevo2014} consequently adds
$\mathbf c^4\mathbf d$. The specialization
$\mathbf c\mapsto 1+x$, $\mathbf d\mapsto 2x$ gives the same
$h$-increment $2x(1+x)^4$. The exterior cell and all the
proper restrictions contribute the same terms before and after
the insertion.

\subsection{The quadratic root test}\label{sec:roots}

Write $L_m(x)$ for the polynomial in \eqref{eq:main}.
It has degree five and a simple zero at $x=0$, since the coefficient
of $x$ is $21+2m>0$. Also $L_m(-1)=-93$. For $x\ne 0,-1$,
divide by $x(1+x)^4$ and set $y=x/(1+x)^2$. The quotient is
\begin{equation}\label{eq:quadratic}
Q_m(y)=93y^2+111y+21+2m,\qquad
\operatorname{disc}(Q_m)=4509-744m .
\end{equation}
For $m\ge 7$ the discriminant is negative, so zero is the only
real root of $L_m$. For $0\le m\le 6$ the discriminant is positive,
and the sum and product of the roots of $Q_m$ show that both are
negative. Each such root $y$ gives two distinct real solutions
of $yx^2+(2y-1)x+y=0$, whose discriminant is $1-4y>0$.
Neither solution is $0$ or $-1$, and solutions for distinct
values of $y$ are disjoint. Together with zero, these are five
distinct real roots. This proves Theorem~\ref{thm:family}.

\subsection{Minimality of dimension five}\label{sec:minimal}

By the $\gamma$-nonnegativity theorem of Juhnke-Kubitzke, Murai
and Sieg \cite[Theorem~1.3]{JMS2019}, for any CW-regular
subdivision of $2^V$ the local $h$-polynomial of its barycentric
subdivision is a linear combination of $x^j(1+x)^{n-2j}$ with
coefficients $\gamma_j\ge 0$. Since each $h$-polynomial in
\eqref{eq:local} has constant term $1$, the alternating sum
has constant term zero, so $\gamma_0=0$. At $n=1$ the polynomial
vanishes, and at $n=2,3$ it is a nonnegative multiple of
$x(1+x)^{n-2}$. At $n=4,5$ it factors as
\[
 x(1+x)^{n-4}\bigl(\gamma_1(1+x)^2+\gamma_2 x\bigr).
\]
If $\gamma_1=0$, the factor in parentheses is a monomial or
zero. If $\gamma_1>0$, it is a quadratic of discriminant
$\gamma_2(4\gamma_1+\gamma_2)\ge 0$. These cases prove
Corollary~\ref{cor:dimension}.

\subsection{Computational verification}\label{sec:verification}

The supplementary file \texttt{check\_theorem.py} reconstructs the
face poset from simplicial refinements of the cell closures, checks
the attaching boundaries and proper restrictions for representative
parameters, and computes the local polynomials by exact chain
enumeration. It checks five distinct real roots for $0\le m\le 6$
and certifies that $x=0$ is the only real root for every $m\ge 7$.
The supplementary file \texttt{README.md} describes the refinement
and gives the command, runtime and expected output.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} contains the exact rational verification script \texttt{check\_theorem.py} and usage instructions.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}

@article{Athanasiadis2025,
  author  = {Athanasiadis, Christos A.},
  title   = {Local {$h$}-polynomials, Uniform Triangulations and Real-rootedness},
  journal = {Combinatorica},
  year    = {2025},
  volume  = {45},
  pages   = {36},
  doi     = {10.1007/s00493-025-00162-2}
}

@article{Stanley1992,
  author  = {Stanley, Richard P.},
  title   = {Subdivisions and local {$h$}-vectors},
  journal = {J. Amer. Math. Soc.},
  year    = {1992},
  volume  = {5},
  pages   = {805--851},
  doi     = {10.1090/S0894-0347-1992-1157293-9}
}

@article{MuraiNevo2014,
  author  = {Murai, Satoshi and Nevo, Eran},
  title   = {The flag {$f$}-vectors of {Gorenstein*} order complexes of dimension 3},
  journal = {Proc. Amer. Math. Soc.},
  year    = {2014},
  volume  = {142},
  pages   = {1527--1538},
  doi     = {10.1090/S0002-9939-2014-11897-1},
  eprint  = {1108.0572},
  archivePrefix = {arXiv}
}

@article{JMS2019,
  author  = {Juhnke-Kubitzke, Martina and Murai, Satoshi and Sieg, Richard},
  title   = {Local {$h$}-Vectors of Quasi-Geometric and Barycentric Subdivisions},
  journal = {Discrete Comput. Geom.},
  year    = {2019},
  volume  = {61},
  pages   = {364--379},
  doi     = {10.1007/s00454-018-9986-z},
  eprint  = {1704.08057},
  archivePrefix = {arXiv}
}

@article{Chan1994,
  author  = {Chan, Clara},
  title   = {On subdivisions of simplicial complexes: Characterizing local {$h$}-vectors},
  journal = {Discrete Comput. Geom.},
  year    = {1994},
  volume  = {11},
  pages   = {465--476},
  doi     = {10.1007/BF02574019}
}

@article{Stanley1994,
  author  = {Stanley, Richard P.},
  title   = {Flag {$f$}-vectors and the {$cd$}-index},
  journal = {Math. Z.},
  year    = {1994},
  volume  = {216},
  pages   = {483--499},
  doi     = {10.1007/BF02572336}
}

@article{Reading2004,
  author  = {Reading, Nathan},
  title   = {The {$cd$}-index of {Bruhat} intervals},
  journal = {Electron. J. Combin.},
  year    = {2004},
  volume  = {11},
  pages   = {R74},
  doi     = {10.37236/1827}
}

@article{BrentiWelker2008,
  author  = {Brenti, Francesco and Welker, Volkmar},
  title   = {{$f$}-Vectors of barycentric subdivisions},
  journal = {Math. Z.},
  year    = {2008},
  volume  = {259},
  pages   = {849--865},
  doi     = {10.1007/s00209-007-0251-z}
}

@incollection{Branden2015,
  author    = {Br{\"a}nd{\'e}n, Petter},
  title     = {Unimodality, log-concavity, real-rootedness and beyond},
  booktitle = {Handbook of Enumerative Combinatorics},
  editor    = {B{\'o}na, Mikl{\'o}s},
  pages     = {437--483},
  publisher = {CRC Press},
  year      = {2015},
  doi       = {10.1201/b18255-13}
}

@incollection{Athanasiadis2016,
  author    = {Athanasiadis, Christos A.},
  title     = {A survey of subdivisions and local {$h$}-vectors},
  booktitle = {The Mathematical Legacy of Richard P. Stanley},
  pages     = {39--51},
  publisher = {Amer. Math. Soc.},
  year      = {2016},
  doi       = {10.1090/mbk/100/02}
}

@article{KatzStapledon2016,
  author  = {Katz, Eric and Stapledon, Alan},
  title   = {Local {$h$}-polynomials, invariants of subdivisions, and mixed {Ehrhart} theory},
  journal = {Adv. Math.},
  year    = {2016},
  volume  = {286},
  pages   = {181--239},
  doi     = {10.1016/j.aim.2015.09.010}
}
\endgroup
\end{document}